\documentclass[11pt,a4paper]{article}

\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123C57}
\definecolor{accent}{HTML}{006963}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={Sharp Gaussian approximation for off-diagonal Gram matrices with independent log-concave rows}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\law}{\mathcal L}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arx}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\allowdisplaybreaks[2]
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\begin{flushleft}
{\sffamily\bfseries\color{ink}\LARGE Sharp Gaussian approximation for off-diagonal\\[3pt]
Gram matrices with independent log-concave rows\par}
\vspace{7pt}
{\sffamily\color{accent}A conditional entropy bound for random linear images}
\end{flushleft}
\begin{abstract}
For $k$ independent isotropic log-concave rows in $\R^n$, the total variation distance from their normalized off-diagonal Gram coordinates to independent standard Gaussians has order $\min(1,\sqrt{k^3/n})$ for $k\ge3$. The relative entropy has order $k^3/n$ for $3\le k\le n+1$. The row laws may differ. The main estimate concerns the conditional entropy of a vector projected along $r$ independent log-concave directions. We condition on affine slices of a moment-measure source and control the log determinant of its compressed Hessian by sequential pivots. A triangle test gives the matching small-distance bound by a truncation using the upper entropy estimate.
\end{abstract}

\section{Results}
Isotropic means mean zero and covariance $I$. Write $\gamma_m$ for standard Gaussian measure on $\R^m$, $D$ for relative entropy with natural logarithms, $h$ for differential entropy, and $\TV(P,Q)=\sup_B|P(B)-Q(B)|$. Constants $c,C>0$ are universal and may change between displays.

Let $X_1,\dots,X_k$ be independent isotropic log-concave vectors in $\R^n$. Put
\[
 Z_{ij}=n^{-1/2}\langle X_i,X_j\rangle,\qquad
 P=\law((Z_{ij})_{1\le i<j\le k}),\qquad m=\tbinom{k}{2}.
\]
\begin{thm}[Independent rows]\label{main}
For $k\ge3$ and $n\ge1$,
\begin{equation}\label{tv}
 c\min\{1,\sqrt{k^3/n}\}\le\TV(P,\gamma_m)
 \le C\min\{1,\sqrt{k^3/n}\}.
\end{equation}
For $3\le k\le n+1$,
\begin{equation}\label{ent}
 c k^3/n\le D(P\|\gamma_m)\le C k^3/n.
\end{equation}
Along any sequence with $k\ge3$ and $k+n\to\infty$, the distance tends to zero if and only if $k^3/n\to0$, and tends to one if and only if $k^3/n\to\infty$.
\end{thm}

This answers the row-independence question in Bubeck and Ganguly \cite[\S6]{BG} with the logarithmic loss removed. Their $n,d$ are our $k,n$. The diagonal is discarded. The column-independence question is separate. A universal limiting function in the critical window is not asserted.

\begin{thm}[Random linear images]\label{random}
Let $X,Y_1,\ldots,Y_r$ be independent isotropic log-concave vectors in $\R^n$, $1\le r\le n$, and let $A$ have rows $Y_i^{\mathsf T}/\sqrt n$. Then
\begin{equation}\label{randomEq}
 \E_A D(\law(AX\mid A)\|\gamma_r)\le C r^2/n.
\end{equation}
For $2\le r\le n$, the left-hand side is at least $cr^2/n$ for every choice of the row laws.
\end{thm}
The bound applies with the realized directions disclosed. The expected relative entropy of the whitened image $(AA^{\mathsf T})^{-1/2}AX$ is at most the same bound, by entropy decomposition at fixed covariance. In particular, taking Gaussian $Y_i$ gives the bound $Cr^2/n$ averaged over Haar orthonormal $r$-frames, since the whitened frame is right-orthogonally invariant. For $r=1$ it gives a conditional entropic analogue of the scalar inner-product approximation studied by Liu \cite{Liu}.

\begin{thm}[Masks]\label{mask}
Let $G$ be a finite simple graph with a vertex order and $r_i$ the number of neighbors of $i$ earlier in that order. If $\max_i r_i\le n$, the vector of edge coordinates has law $P_G$ satisfying
\begin{equation}\label{maskEq}
 \frac{c\,t(G)}{n}\le D(P_G\|\gamma_{|E(G)|})\le \frac Cn\sum_i r_i^2,
\end{equation}
where $t(G)$ counts unordered triangles.
\end{thm}
For a complete graph the bounds match up to constants. For triangle-free masks the lower bound vanishes. The Gaussian masked model and its finer graph-dependent behavior were studied in \cite{BBH}.

\paragraph{Provenance and proof strategy.}
The entropy chain rule and triangle detector follow the program of \cite{BG}. We use the moment-map representation and existing quadratic estimates of \cite{CK,Let,Liu}, with the needed derivations in the appendix. The steps introduced here are the slice entropy inequality in the present application, the averaged compression estimate and their combination for random directions. We also give a mask lower bound and a two-sided total variation rate. None of the arguments requires a bound on the full KLS constant.

\section{Entropy on the source fibers}
First take $X$ with a regular law $\mu$ having density $e^{-V}$ on a bounded open convex set $K$, zero off $K$, with $V$ smooth and convex on a neighborhood of $\overline K$. We can take $K$ with smooth strictly convex boundary. By the classical moment-measure representation in the regular case \cite{CEK,Kl,CK}, there is a smooth strictly convex $\psi$ with
\[
 W\sim\nu=e^{-\psi(w)}\dd w,\qquad X=\nabla\psi(W),\qquad H=\nabla^2\psi(W)>0.
\]
The gradient is a diffeomorphism onto $K$, and $H$ and $\nabla\psi$ are bounded for this fixed target. The source has exponential tails. Translate its argument to center $W$. We use the estimates
\begin{align}
 \E H=I,\qquad \E\tr H^2\le 2n,\qquad \Var(\tr H)&\le 10n, \label{inputs}\\
 \Var(Y^{\mathsf T}B Y)&\le8\tr B^2 \quad (B\succeq0), \label{quad}
\end{align}
where $Y$ is any isotropic log-concave vector in $\R^n$. See Appendix~\ref{app}. Here $\tr H^2$ denotes $\tr(H^2)$.

\begin{lem}[Volume of the source Hessian]\label{vol}
For $L=\log\det H$ one has $-Cn\le\E L\le0$ and $\Var L\le4n$.
\end{lem}
\begin{proof}
The change of variables gives $L=V(X)-\psi(W)$, so $\E L=h(X)-h(W)$. For any log-concave probability density $e^{-U}$ the variance of $U$ under that law is at most $n$. Indeed, by Pr\'ekopa's theorem
\[
 a\longmapsto \log\int e^{-aU(x/a)}\dd x
 = n\log a+\log\int e^{-aU(z)}\dd z
\]
is concave on $a>0$. Differentiating twice at one gives the claim. Integrability at nearby exponents follows from log-concavity and integrability. This yields the variance bound for $L$ without independence.

Let $\psi^*$ be the convex conjugate. Functional Santal\'o \cite[Thm.~1.2]{Leh} gives $\int e^{-\psi^*}\le (2\pi)^n$ because $\nu$ is centered. Nonnegativity of relative entropy against normalized $e^{-\psi^*}$ and the identity $\E W\cdot\nabla\psi(W)=n$ give
\[
 h(X)\le \E\psi^*(X)+n\log(2\pi)=n-h(W)+n\log(2\pi).
\]
The slicing bound \cite[eq.~(6)]{KL} gives $h(X)\ge-Cn$ in isotropic position. Hence $\E L\ge-C'n$. Concavity of log determinant and $\E H=I$ give the upper bound. Compare also \cite[eq.~(1.2) and discussion]{Zhang}.
\end{proof}

\begin{lem}[Fiber entropy]\label{fiber}
For any deterministic full row rank $r\times n$ matrix $A$,
\begin{equation}\label{fiberEq}
 h(AX)\ge h(\gamma_r)+\E\log\det(AHA^{\mathsf T})
                  -\tfrac12\log\det(AA^{\mathsf T}).
\end{equation}
\end{lem}
\begin{proof}
Put $U=(AA^{\mathsf T})^{-1/2}A$ and complete its rows to an orthogonal matrix by rows $U_\perp$. Write $S=UW$, $T=U_\perp W$. For fixed $T=t$, the conditional density of $S$ is proportional to
$\exp(-\psi(U^{\mathsf T}s+U_\perp^{\mathsf T}t))$.
Its score at $S$ is $-UX$. The Gaussian logarithmic Sobolev inequality \cite{Gross}, in the form
\[
 h(f)\ge h(\gamma_r)+\tfrac12(r-J(f)),\qquad
 J(f)=\int|\nabla\log f|^2 f,
\]
follows by expanding $D(f\|\gamma_r)\le I(f\|\gamma_r)/2$ and integrating by parts. The slice has exponential tails and bounded score. The average of its Fisher information is $\E|UX|^2=r$, so $h(S\mid T)\ge h(\gamma_r)$.

On each slice $s\mapsto U\nabla\psi(U^{\mathsf T}s+U_\perp^{\mathsf T}t)$ is the gradient of a strictly convex function with positive definite Hessian $UHU^{\mathsf T}$. It is injective with a smooth inverse on its image. Thus
\[
 h(UX)\ge h(UX\mid T)=h(S\mid T)+\E\log\det(UHU^{\mathsf T}).
\]
These entropies are finite. The joint and marginal laws of the source coordinates are full-dimensional log-concave, as is $UX$. Interlacing bounds the negative part of the log determinant of the compression by $|L|+\tr H$, and the positive part by $\tr H$. The same argument uses a trivial conditioning variable when $r=n$. Rescaling gives \eqref{fiberEq}.
\end{proof}

\section{Random compression of a positive matrix}
We use Carbery--Wright \cite[Thms.~7--8]{CW} in two elementary fixed-degree forms. A polynomial of degree at most six under any log-concave law has both $L^4$ and $L^6$ norms bounded by a universal multiple of its $L^2$ norm. A nonnegative quadratic $R$ of mean one under such a law satisfies $\PP(R\le u)\le C\sqrt{u}$.

\begin{lem}[Scalar pivot]\label{pivot}
Let $B\succeq0$ be nonzero and $Y$ isotropic log-concave. With $R=Y^{\mathsf T}BY/\tr B$,
\[
 0\le -\E\log R\le C\frac{\tr B^2}{(\tr B)^2}.
\]
\end{lem}
\begin{proof}
Write $v=\E(R-1)^2$. On $R\ge1/2$ we have $0\le R-1-\log R\le C(R-1)^2$. On the complement its contribution is bounded by
$\|(\log R)_-\|_2\,\PP(R<1/2)^{1/2}\le Cv$.
Indeed the small-ball bound gives a bounded logarithmic second moment there, and the fourth moment of $R-1$ is $O(v^2)$. Now apply \eqref{quad} and $\E R=1$.
\end{proof}

\begin{prop}[Averaged log determinant]\label{det}
Let $H>0$ be any random symmetric matrix satisfying \eqref{inputs} and Lemma~\ref{vol}, independent of the matrix $A$ in Theorem~\ref{random}. Then for $1\le r\le n$,
\begin{equation}\label{detEq}
 0\le-\E\log\det(AHA^{\mathsf T})\le C r^2/n.
\end{equation}
\end{prop}
\begin{proof}
All row ranks are full almost surely by absolute continuity. Jensen gives the first inequality since $\E AHA^{\mathsf T}=I_r$. First suppose $r\le n/2$. Denote the projection onto the span of $H^{1/2}Y_1,\ldots,H^{1/2}Y_j$ by $P_j$ and put
\[
 B_j=H^{1/2}(I-P_j)H^{1/2},\quad b_j=\tr B_j/n,\quad
 \ell_j=\tr(P_j H).
\]
For $0\le j<r$ the next squared Gram--Schmidt pivot is
\[
 q_{j+1}=Y_{j+1}^{\mathsf T}B_jY_{j+1}/n.
\]
The log determinant is the sum of their logarithms. We show $-\E\log q_{j+1}\le C(j+1)/n$.

\paragraph{Trace lost in the span.}
Let $A_j$ be the first $j$ rows of $A$. For $j>0$, write $M=A_jHA_j^{\mathsf T}$. The diagonal entries have mean one and variance at most $C/n$ by conditioning on $H$ and using \eqref{quad} and \eqref{inputs}. For two different rows the second moment of the corresponding entry is $\E\tr H^2/n^2\le2/n$ by isotropy. Hence
\[
 \E\|M-I_j\|_{\HS}^2\le C j^2/n.
\]
Let $P_-$ denote the projection onto the right singular vectors of $A_jH^{1/2}$ for positive squared singular values below $1/2$. Thus
\[
 \E\operatorname{rank}P_-\le 4\E\|M-I_j\|_{\HS}^2,\qquad
 P_j\preceq 2H^{1/2}A_j^{\mathsf T}A_jH^{1/2}+P_- .
\]
Taking the trace against $H$, then using independence in the first term and Cauchy--Schwarz in the second, gives
\begin{equation}\label{loss}
 \E\ell_j\le \frac{2j}{n}\E\tr H^2+
 \sqrt{\E\operatorname{rank}P_-\,\E\tr H^2}\le Cj.
\end{equation}
This holds for $j=0$ with zero lost trace. Pointwise $\ell_j^2\le j\tr H^2$. Since $b_j=(\tr H-\ell_j)/n$, we obtain
\begin{equation}\label{bad}
 1-\E b_j\le Cj/n,\qquad
 \E(b_j-1)^2\le C(j+1)/n,\qquad
 p_j:=\PP(b_j<1/2)\le C(j+1)/n .
\end{equation}

\paragraph{Small remaining trace.}
Let $\lambda_1\le\cdots\le\lambda_n$ be the eigenvalues of $H$. The minimum trace principle and arithmetic-geometric mean give
\[
 b_j\ge\frac1n\sum_{i=1}^{n-j}\lambda_i
 \ge \frac{n-j}{n}\exp\!\left(\frac{L-\tr H}{n-j}\right).
\]
Here the omitted logarithms are at most $\tr H$. On the event $F_j=\{b_j<1/2\}$ this yields
\[
 \E[\1_{F_j}(-\log b_j)]
 \le C p_j+\frac2n\sqrt{p_j}\big(\sqrt{\Var L}+\sqrt{\Var(\tr H)}\big)
 \le C(j+1)/n.
\]
We used $n-j\ge n/2$, Lemma~\ref{vol} and \eqref{inputs}. Off $F_j$, $b_j-1-\log b_j\le C(b_j-1)^2$. Adding $1-\E b_j$ and applying \eqref{bad} gives $-\E\log b_j\le C(j+1)/n$.

\paragraph{From traces to pivots.}
Apply Lemma~\ref{pivot} conditionally on $H,Y_1,\dots,Y_j$. The extra cost $-\E\log(q_{j+1}/b_j)$ is at most
\[
 C\E\frac{\tr B_j^2}{(\tr B_j)^2}
 \le C p_j+\frac{4C}{n^2}\E\tr H^2\le C(j+1)/n,
\]
since $0\preceq B_j\preceq H$. Summation proves \eqref{detEq} in the first range.

\paragraph{Large compressions.}
For any $r\le n$, taking $H=I$ in the pivot formula gives
\[
 -\E\log\det(AA^{\mathsf T})
 \le Cr+\sum_{j=0}^{r-1}\log\frac{n}{n-j}\le Cr+n.
\]
The sum is bounded by integrating $-\log(1-x/n)$ over $[0,n]$. Interlacing for the orthonormal compression gives
\[
 \log\det(AHA^{\mathsf T})\ge\log\det(AA^{\mathsf T})+L-\tr H .
\]
This costs $O(n)$ in expectation, which suffices when $r>n/2$. All log determinants above are integrable, since positive parts are bounded by traces and the displayed estimates control negative parts.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{random}]
For fixed $A$, the relative entropy is
$h(\gamma_r)-h(AX)+(\tr AA^{\mathsf T}-r)/2$.
Average Lemma~\ref{fiber} and use $\E AA^{\mathsf T}=I_r$ and $\E\log\det(AA^{\mathsf T})\le0$. Proposition~\ref{det} proves \eqref{randomEq} for a regular $X$.

For a general $X$, convolve with a centered Gaussian of variance decreasing to zero, restrict to increasingly large balls, renormalize, center and whiten. The resulting regular vectors converge in distribution with convergence of all fixed moments by choosing the radii sufficiently large at each step. The expected conditional entropy equals
$D(\law(A,AX)\|\law(A)\otimes\gamma_r)$. Its lower semicontinuity under weak convergence gives the result with $A$ unchanged.
\end{proof}

\section{Conditioning on the visible edges}
\begin{proof}[Proof of Theorem~\ref{mask} and sharpness in Theorem~\ref{random}]
Reveal at step $i$ the vector of edges to its $r=r_i$ earlier neighbors. Given the earlier rows it has law $\law(AX_i\mid A)$ from Theorem~\ref{random}. Conditioning instead on the earlier revealed edges $\mathcal F$ can only decrease the expected relative entropy by convexity. The chain rule gives the upper bound, with zero cost for empty steps.

For the lower bound, fix a nonempty step. With $S=AA^{\mathsf T}$, the conditional mean given $\mathcal F$ is zero and the conditional covariance is $C_0=\E[S\mid\mathcal F]$. Let $B$ be zero on the diagonal and equal to $S_{ab}$ on each ordered pair of distinct earlier neighbors whose mutual edge was revealed, and zero elsewhere. Thus $B$ is $\mathcal F$-measurable since $S_{ab}=Z_{ab}/\sqrt n$ off the diagonal, using the original vertex names. Let $u$ count these ordered pairs. Then
\[
 \tr((C_0-I)B)=\tr B^2,\qquad \E\tr B^2=u/n .
\]
Among laws with covariance $C_0$ and zero mean the Gaussian has maximal entropy. Hence the expected conditional cost is at least
\[
 \tfrac12\E\tr(C_0-I-\log C_0)
 \ge c\,\E\tr\big((C_0-I)^2(I+C_0)^{-1}\big)
 \ge c\,\frac{(u/n)^2}{\E\tr((I+C_0)B^2)}
\]
when $u>0$. We used the scalar inequality $x-1-\log x\ge c(x-1)^2/(1+x)$ and Hilbert--Schmidt Cauchy--Schwarz with weights $(I+C_0)^{\pm1/2}$. The matrices $S$ and $C_0$ are positive definite almost surely.

In the denominator we can replace $C_0$ by $S$ under the expectation. Expand $\tr(SB^2)=\sum_{a,b,c}S_{ab}B_{bc}B_{ca}$. For $a=b$ the contribution per allowed pair is $\E |X_a|^4/n^3\le C/n$ by \eqref{quad}. For distinct $a,b,c$ the expectation of each nonzero summand is $1/n^2$ by successive isotropy. There are at most $ru$ such terms, and $r\le n$. This bounds the denominator by $Cu/n$. Each triangle is counted twice at its last vertex, which proves the lower bound in \eqref{maskEq}.

Using $\mathcal F=\sigma(A)$ in the single-step argument with every pair visible gives the lower bound $cr(r-1)/n$ in Theorem~\ref{random}.
\end{proof}

\section{Total variation in all regimes}
\begin{proof}[Proof of Theorem~\ref{main}]
Theorem~\ref{mask} on the complete graph gives \eqref{ent} since $\binom k3\asymp k^3$ for $k\ge3$. Pinsker's inequality gives the upper bound in \eqref{tv} whenever $k\le n+1$. In the remaining range use $\TV\le1$.

Write $N=\binom k3$, $Q=\gamma_m$, $\delta=\sqrt{N/n}$ and define the statistic
\[
 T=N^{-1/2}\sum_{a<b<c}Z_{ab}Z_{bc}Z_{ac}.
\]
Under $Q$ the mean is zero and the variance is one by orthogonality. Under $P$ each product has expectation $1/\sqrt n$, so $\E_P T=\delta$. Moreover
\begin{equation}\label{variance}
 \Var_P T\le C(1+k/n+k^2/n^2).
\end{equation}
In fact each product has bounded second moment by H\"older and fixed-degree moment comparison for the $Z_{ab}$ under the product row law. Disjoint triangles are independent. For triangles sharing an edge $ab$ the products are conditionally independent given $X_a,X_b$, each with conditional expectation $Z_{ab}^2/\sqrt n$. Thus the covariance is $O(1/n)$. For a single shared vertex $a$ the conditional expectation given $X_a$ is $|X_a|^2/n^{3/2}$, giving covariance $O(1/n^2)$ by \eqref{quad}. There are $O(k^4)$ and $O(k^5)$ such ordered pairs respectively.

If $\delta<1$, then $k\le n+1$. By \eqref{ent}, the unnormalized Hellinger distance
$H_0=(\int(\sqrt{dP}-\sqrt{dQ})^2)^{1/2}$ is at most $C\delta$. By \eqref{variance} both second moments are bounded. The fourth moments are bounded by \cite[Thm.~7]{CW} since $T$ is a polynomial of degree six in the independent rows, and of degree three in the Gaussian comparison coordinates. For $f=T\1_{\{|T|>M\}}$, Cauchy--Schwarz yields
\[
 |(\E_P-\E_Q) f|
 \le H_0\big(2\E_P f^2+2\E_Q f^2\big)^{1/2}\le C\delta/M .
\]
Choose a fixed $M$ large enough that the last bound is at most $\delta/2$. The remaining statistic is bounded by $M$, so $2M\TV(P,Q)\ge\delta/2$.

For $\delta\ge1$, Cauchy--Schwarz against the total variation measure gives
\[\delta^2\le2\TV(P,Q)(\E_P T^2+\E_Q T^2) .\]
The sum of second moments is $O(\delta^2)$ by \eqref{variance}. This proves \eqref{tv}.

If $k^3/n\to\infty$, the sum of the two error probabilities of the test $T>\delta/2$ is
\[
 O\!\left(n/k^3+1/k^2+1/(kn)\right)=o(1)
\]
by Chebyshev. Conversely, along a subsequence with bounded $k^3/n$ and $k\le n+1$, the bound $\TV\le\sqrt{1-\exp(-D(P\|Q))}$ from Hellinger affinity keeps the distance away from one.

\emph{Qualification for fixed parameters.} If the parameters do not grow, the last converse need not hold for singular laws with $k>n+1$. We therefore take the limit assertions about convergence to one with $k+n\to\infty$. Under this hypothesis bounded $k^3/n$ implies $k\le n+1$ eventually. The equivalence for convergence to zero follows directly from \eqref{tv}.
\end{proof}

\appendix
\section{Verification of the moment inputs}\label{app}
This appendix supplies the parts of recent work needed above. The matrix argument is the weighted version of the proof of Chen--Klartag \cite[Thm.~1.5]{CK} due to Letwin \cite{Let}, as detailed also in \cite{Notes}. The last identity is the scalar trace case of Liu's covariance calculation. These are prior ingredients.

\paragraph{Weighted Hessian energy.}
In source coordinates use summation over repeated indices and write $H^{ab}=(H^{-1})_{ab}$. Define
\[
 \mathcal L f=H^{ab}\partial_{ab} f - V_a(\nabla\psi)\partial_a f
 =e^\psi\operatorname{div}(e^{-\psi}H^{-1}\nabla f).
\]
The divergence form follows from symmetry of third derivatives and
$\log\det H=-\psi+V(\nabla\psi)$. Ordinary integration by parts gives $\E H=\E XX^{\mathsf T}=I$. Twice differentiating the log determinant yields
\[
 \mathcal LH+H=A_0+Q_0,\qquad
 A_0=H\nabla^2 V(\nabla\psi)H,\qquad
 (Q_0)_{ij}=\tr(H^{-1}\partial_i H H^{-1}\partial_j H).
\]
Both terms are positive semidefinite. For a fixed $B\succeq0$ let
\[
 S=\tr(BHBH),\qquad D_B=H^{ab}\tr(B\partial_aH B\partial_bH),
 \qquad C_B=\tr(BHBQ_0).
\]
Then $\mathcal LS+2S=2(D_B+C_B+\tr(BHBA_0))\ge0$.
Pointwise $C_B\ge D_B$. Indeed a constant change of variables $w=Pz$ at the chosen point transforms $H$ to $P^{\mathsf T}HP$ and $B$ to $P^{-1}BP^{-\mathsf T}$. In each contraction a third derivative transforms covariantly in all three slots and the inverse matrices transform contravariantly, so $C_B,D_B$ are unchanged. Choose $P$ so the transformed $H$ is the identity and the transformed $B$ is diagonal with entries $b_i$. In these coordinates
\[
 C_B-D_B=\tfrac12\sum_{i,j,a}(b_i-b_j)^2\psi_{ija}^2.
\]

To justify integration, set $w_0=\psi-\min\psi+1$. Its sublevels are compact and $\mathcal Lw_0=n-\nabla V(X)\cdot X$ is bounded. Take a smooth nonincreasing cutoff $\eta$ equal to one up to 1 and zero beyond 2, and $\chi_R=\eta(w_0/R)$. For smooth nonnegative compactly supported $u\ge|\eta''|$, test $\mathcal Lw_0$ against
$q_R(w_0)=R^{-1}\int_{w_0/R}^\infty u(s)\dd s$.
Integration by parts shows that
\[
 R^{-2}\E[u(w_0/R)\nabla w_0^{\mathsf T}H^{-1}\nabla w_0]
 =\E[q_R(w_0)\mathcal Lw_0]=O(R^{-1}).
\]
The chain rule now implies $\E|\mathcal L\chi_R|=O(R^{-1})$ for this fixed regular target. Since $S$ is bounded, symmetry and monotone convergence applied to $\chi_R(\mathcal LS+2S)$ give $\E S\ge2\E D_B$.
The Brascamp--Lieb variance inequality for $\nu$, summed over the entries of $B^{1/2}HB^{1/2}$, gives
\[
 \E S-\tr B^2\le \E D_B,\qquad
 \E\tr(BHBH)\le2\tr B^2.
\]
One may first apply Brascamp--Lieb on convex sublevels of $\psi$ with conditional measure and then exhaust, since the energy is finite. Taking $B=I$ gives the matrix bound in \eqref{inputs}.

\paragraph{Quadratics.}
For regular $Y=\nabla\psi(W)$ and $B>0$, put $Z=B^{1/2}Y$ and $K_0=B^{1/2}HB^{1/2}$. Ordinary source integration by parts gives
$\E[Z_i g(Z)]=\E[(K_0\nabla g(Z))_i]$ for smooth compactly supported $g$. The squared homogeneous $H^{-1}$ norm of $z_i$ under $\law(Z)$, defined by duality against functions of gradient $L^2$ norm at most one, is therefore bounded by $\E|K_0 e_i|^2$ by density \cite[Prop.~27]{BK}. Apply the log-concave variance inequality of \cite[Prop.~10]{BK} to $|z|^2$. All first derivatives have mean zero, and both the function and its gradient are square integrable. Consequently
\[
 \Var |Z|^2\le4\sum_i\|z_i\|_{H^{-1}}^2
 \le4\E\tr K_0^2\le8\tr B^2.
\]
Taking $B+\epsilon I$ and using regular approximation with convergence of fourth moments proves \eqref{quad} in full generality.

\paragraph{Trace fluctuation.}
Let $U=|X|^2$ and $T=\tr H$. For $L_0=\Delta-\nabla\psi\cdot\nabla$ we have $L_0\psi=T-U$. Ordinary weighted integration by parts and the integrated Euclidean Bochner identity give respectively
\[
 \E[U(U-T)]=2\E X^{\mathsf T}HX,\qquad
 \E(T-U)^2=\E\tr H^2+\E X^{\mathsf T}HX .
\]
The second identity follows first for compactly supported smooth $f$ by integrating
$\tfrac12L_0|\nabla f|^2-\nabla f\cdot\nabla L_0 f
=\|\nabla^2 f\|_{\HS}^2+\nabla f^{\mathsf T}H\nabla f$.
Apply it to $\psi$ multiplied by Euclidean cutoffs on balls of radii tending to infinity. The first and second derivatives are uniformly bounded since $\psi$ grows at most linearly and $X,H$ are bounded. The same exhaustion works for the first identity. As $\E U=\E T=n$, subtraction gives
\[
 \Var T=\Var U-3\E X^{\mathsf T}HX+\E\tr H^2\le10n.
\]
This completes the verification.

\section{Scope and dependencies}
The statements concern independent rows with exact isotropy. They do not establish the corresponding column-only claim, the full diagonal model, or a limiting critical profile. No unproved KLS or slicing conjecture is used. The representation, compact-target regularity, Gaussian logarithmic Sobolev inequality, functional Santal\'o inequality, slicing theorem, negative Sobolev estimate and polynomial moment comparison are external inputs. The recent moment estimates are derived above to make the argument independent of version-specific details. We checked the arguments of \cite[Theorems 1.2 and 2.5]{Let} and \cite[Lemma 3.1, eq.~(3.4)]{Liu} in the versioned arXiv HTML, together with \cite{CK,Notes}.

\par\medskip\noindent AI tools used: ChatGPT
\end{document}